\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr}
\usepackage{tikz}
\definecolor{ink}{RGB}{19,67,103}
\definecolor{curve}{RGB}{0,99,103}
\definecolor{nodecolor}{RGB}{151,64,16}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Sharp stability near density one quarter for Boolean degree one on binary matrices},
 pdfauthor={Luca Pezzullo},pdfsubject={Algebraic combinatorics},
 pdfkeywords={bilinear forms graph, Boolean degree one, stability, Fourier analysis, additive energy}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\C}{\mathcal C}
\newcommand{\Ext}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\D}{\mathcal D}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\fontsize{16}{19}\selectfont\bfseries
Sharp stability near density one quarter\\[3pt]
for Boolean degree one on binary matrices\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
\textit{University of Padova, Italy}\\[1pt]
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
2 January 2027
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
OpenAI ChatGPT was used extensively to develop the constructions, discover and internally check the proofs, search the literature, design and run supplementary computations, and draft, translate and revise this article.
\par\medskip
\noindent\textbf{Abstract.}
Let $f$ be a Boolean function of a uniformly random binary matrix. Write $\mu$ for its mean, $\delta$ for its distance in probability from the Boolean functions of Fourier degree at most one, and $\varepsilon$ for its squared Fourier mass above rank one. As $\delta$ tends to zero and $\mu$ tends to one quarter, we determine the sharp lower envelope of $\varepsilon/\delta^2$ in terms of $(\mu-1/4)/\delta$. It rises from $3/4$ to $2$ through three intermediate regimes. We determine the local boundary above which $\varepsilon\ge 2\delta^2$. At the lower end we prove a finite inequality and classify equality by three cosets of a common binary subspace. At excess energy $o(\delta^3)$ we determine the full limiting region for the distance to equality and the displacement from a dyadic density. The sharp asymptotic constants are $4$ without further constraints, $8$ at the same mean and $2$ at the same distance, subject to the relevant arithmetic conditions.
\par\medskip
\noindent\textit{MSC 2020.} Primary 05E30. Secondary 43A25, 11B30.\\
\textit{Keywords.} Bilinear forms graph, Boolean degree one, Fourier stability, extremizers, additive energy.
\par\endgroup

\section{Introduction}
A row and a column of a random matrix share one bit. This small overlap has a substantial effect on Boolean approximation. For example, on one level of that bit one may take the union of a rare row event and a rare column event. Keeping just one event costs about the probability of the other, while the error in adding their indicators is confined to their intersection. At density one quarter a second shared bit allows \emph{three} distinct column directions to enter the problem. We determine when all three are needed and how the optimal configuration changes as the density increases.

Let $M$ be uniform on $\F_2^{m\times n}$, where $m,n\ge2$ may vary. The character indexed by $D$ is $(-1)^{\sum D_{ij}M_{ij}}$. Its degree is $\rk D$ over $\F_2$. Let $P$ denote orthogonal projection onto the characters of degree at most one, including the constant. Write $\C$ for the Boolean functions in the range of $P$. For $f$ with values in $\{0,1\}$ set
\[
  \mu=\E f,\quad \eps=\|(I-P)f\|_2^2,\quad
  \delta=\dist(f,\C),\qquad \dist(f,g)=\Prb(f\ne g).
\]
Distance to a class is the infimum of these distances, with value $+\infty$ for the empty class. We also write $\delta(g)$ and $\eps(g)$ for the corresponding quantities of a function $g$.

By \cite[Theorem~1.1]{class}, the rules in $\C$ have the following description. Fix a nonzero row $h$ and a nonzero column $x$. On each level of $hMx$, use a Boolean function of $hM$ alone or of $Mx$ alone. The choices on the two levels may differ. All our arguments work directly with this class of rules.

\subsection{The transition}
The interior estimate of \cite[Theorem~1.2 and Corollary~1.3]{local} gives the sharp asymptotic constant $2$ at fixed dyadic means between $1/4$ and $1/2$. At mean $1/4$, \cite[Proposition~7.1]{local} gives examples with $\eps/\delta^2\to3/4$ and leaves the optimal constant open. The next theorem answers the endpoint question and resolves the intervening scale.

\begin{theorem}\label{th:curve}
Suppose $\delta\to0$ through positive values, $\mu\to1/4$ and $(\mu-1/4)/\delta\to\gamma$ in the extended real line. Then
\[
  \liminf\frac{\eps}{\delta^2}\ge\Psi(\gamma),\qquad \gamma_*=2+\frac{\sqrt3}{2},
\]
where
\begin{equation}\label{eq:curve}
\Psi(\gamma)=
\begin{cases}
 3/4 & \gamma\le 3/2,\\
 1-(2-\gamma)^2 & 3/2\le\gamma\le2,\\
 \gamma-1 & 2\le\gamma\le\gamma_*,\\
 2-(7-2\gamma)^2/12 & \gamma_*\le\gamma\le7/2,\\
 2 & 7/2\le\gamma .
\end{cases}
\end{equation}
For every $\gamma$ there is a sequence attaining the bound. At $\gamma=0$ we may take $\mu=1/4$ throughout. Complementation gives the result at $3/4$, with parameter $(3/4-\mu)/\delta$.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=2.28cm,y=2.12cm,font=\footnotesize]
\foreach \y/\lab in {.75/{3/4},1/1,2/2}{
\draw[black!14] (-.45,\y)--(4.5,\y);
\node[left] at (-.45,\y){$\lab$};}
\foreach \x/\y/\lab in {1.5/.75/{3/2},2/1/2,2.8660254/1.8660254/{\gamma_*},3.5/2/{7/2}} {
\draw[dashed,black!30] (\x,.53)--(\x,\y);
\node[below] at (\x,.53){$\lab$};}
\draw[->] (-.48,.53)--(4.6,.53) node[right] {$\gamma$};
\draw[->] (0,.49)--(0,2.22) node[above] {$\Psi(\gamma)$};
\node[below] at (0,.53){$0$};
\draw[very thick,curve] (-.45,.75)--(1.5,.75) plot[domain=1.5:2,samples=42] (\x,{1-(2-\x)^2})--(2.8660254,1.8660254);
\draw[very thick,curve] plot[domain=2.8660254:3.5,samples=42] (\x,{2-(7-2*\x)^2/12})--(4.5,2);
\foreach \x/\y in {1.5/.75,2/1,2.8660254/1.8660254,3.5/2}{\fill[nodecolor] (\x,\y) circle [radius=1.8pt];}
\end{tikzpicture}\\[-1pt]
\begin{minipage}{.93\linewidth}\small
\textbf{Figure 1.} Two distinct configurations have the same leading cost at $\gamma_*$. One uses only column events outside a cell of mass $1/4$. The other also places part of the row event there.
\end{minipage}
\end{center}

We also locate the upper transition at positive distance. Let $p=p_*(d)$ and $w=w_*(d)$ be the solutions near zero of
\[
       p(1-2p)=d,\qquad (w-4d)(1-w)=4dp .
\]
Set $x_0(d)=d+(p+w)/2=\tfrac72d+3d^2+16d^3+O(d^4)$.
\begin{theorem}\label{th:upper}
For all sufficiently small $\delta>0$ and $|\mu-1/4|$, if $\mu-1/4\ge x_0(\delta)$, then $\eps\ge2\delta^2$. Equality holds precisely for the following unions, up to transposition. Take a row event $C=C(hM)$. On one level $L$ of $hMx$, take a column event $A=A(Mx)$ with $A\subseteq L$ and
\[
                   \Prb(A)=\Prb(C\cap L)=p_*(\delta).
\]
Use $f=\ind_{C\cup A}$. For every sufficiently small fixed $d>0$, there are examples with $\eps<2\delta^2$ and $(\delta,\mu-1/4)\to(d,x_0(d))$ from below the curve.
\end{theorem}
Thus a continuous threshold cannot be lowered at any sufficiently small positive distance. This assertion concerns the closure of the attainable pairs, since the finite spaces impose arithmetic restrictions.

\subsection{The lower bound and its equality cases}
Define
\[
 d_0(u)=u-\tfrac34u^2,\quad E(u)=\tfrac38u^2(1-u)(2-3u),\quad
 U(u)=\tfrac34(2u-u^2),\quad u_\delta=\tfrac23(1-\sqrt{1-3\delta}).
\]
Thus $d_0(u_\delta)=\delta$.

\begin{theorem}\label{th:finite}
If $|\mu-1/4|\le2^{-18}$ and $0<\delta\le2^{-64}$, then
\[
             \eps\ge E(u_\delta)
              =\tfrac34\delta^2-\tfrac34\delta^3+O(\delta^4).
\]
Up to transposition, translation of the matrix and changes of bases, the equality cases are exactly the following functions. Write $Z$ for the first row, take independent $x_1,x_2$, put $x_3=x_1+x_2$, $s_i=Zx_i$ and $R_0=\{s_1=s_2=0\}$. Write $Y'_i$ for the entries of $Mx_i$ below the first. Then
\begin{equation}\label{eq:ext}
 f=\ind_{C\cup A_1\cup A_2\cup A_3},\qquad
 C=C(Z)\subseteq R_0,\qquad A_i=\{s_i=1,\ Y'_i\in B_i\},
\end{equation}
where the $B_i$ are cosets of a common subspace of $\F_2^{m-1}$ of density $u_\delta$ and $\Prb(C)=\mu-U(u_\delta)$.
\end{theorem}

The cosets can be translated independently. Equality requires $u_\delta$ to be a power of two and the row mass to be available. In particular at mean $1/4$ the bound is attained for $u_\delta=2^{-k}$ with $k$ sufficiently large, $m\ge k+1$ and $n\ge2k+2$. The numerical thresholds in the theorem are sufficient. We make no claim that every pair $(\delta,\mu)$ admits equality. The functions $d_0$ and $E$ already occur for a specific construction in \cite[Proposition~7.1]{local}. The lower bound and the necessity of the common subspace are the issues here.

\subsection{How far can a near-minimizer be from equality?}
Let $\Ext$ be the equality class of Theorem~\ref{th:finite} in the given dimensions, allowing the mean and distance to vary within its range. Subscripts on $\Ext$ specify additional constraints. Set
\[
  \D=\eps-E(u_\delta),\qquad L=\D/\delta^2 .
\]
When $\D=o(\delta^3)$, the natural scale $L$ for the distance to equality is smaller than $\delta$. The relative position of $u_\delta$ among the powers of two matters on this scale.

\begin{theorem}\label{th:triangle}
Suppose $\mu\to1/4$, $\delta\to0$ and $0<\D=o(\delta^3)$. Let $u=2^{-k}$ be the power of two nearest to $u_\delta$. It is eventually unique. The pairs
\[
        \lambda=\frac{u_\delta-u}{L},\qquad
        R=\frac{\dist(f,\Ext)}{L}
\]
are bounded, and their possible limit points over all such sequences form exactly the triangle
\begin{equation}\label{eq:triangle}
              \frac32|\lambda|\le R\le 2-\frac34\lambda .
\end{equation}
All its points occur at mean exactly $1/4$. In the orientation of the approximating extremizer, let $n$ be the row length. If $\mu-U(u)$ belongs to $[0,1/4]\cap 2^{-n}\mathbb Z$, then
\[
   \frac{\dist(f,\Ext_{\mathrm{mean}=\mu})}{L}
      = R+\tfrac32|\lambda|+o(1).
\]
On a subsequence where this condition fails, approximation at distance $o(\delta)$ with the same mean is impossible.
\end{theorem}

\begin{cor}\label{cor:constants}
In the setting of Theorem~\ref{th:triangle}, the sharp asymptotic upper bounds on distance to equality, in units of $L$, are as follows.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Constraints on the approximating function & Upper bound\\
\midrule
None beyond membership in $\Ext$ & $4+o(1)$\\
Same mean, with the stated grid condition & $8+o(1)$\\
Same distance to $\C$, if $\delta=d_0(u)$ & $2+o(1)$\\
Both constraints, if both conditions hold & $2+o(1)$\\
\bottomrule
\end{tabular}
\end{center}
The leading constants remain sharp for inputs of mean $1/4$.
\end{cor}

\paragraph{Context and proof strategy.}
The classical theorem of Friedgut, Kalai and Naor \cite{fkn} treats the Boolean cube. The independent blocks in \cite{rs} and the binary Grassmann scheme in \cite[Theorem~1.3]{flm} give other settings for stability. The bilinear forms graph appears in \cite[Section~6]{fi}. Its binary classification and a global estimate of order $\sqrt{\eps}$ are in \cite{class}. From \cite{local} we use a localization estimate and a bound for sparse errors. We state them explicitly below. No assumption of balance is needed.

After localization, at most three column directions matter. Their overlaps give a six-variable minimization for the leading cost. A separate comparison with a single column locates the upper threshold. At the lower threshold the third term in the Fourier projection records additive energy. The inverse principle that high convolution energy forces concentration on cosets has a long history. See \cite[Proposition~5.4]{et}, \cite[Lemma~4.4]{shao} for related set estimates and \cite[Theorem~1]{chen} for quantitative stability in Young's inequality. We give the short argument needed here and compute the different first-order costs of deleting and adding points. This asymmetry determines the upper edge in \eqref{eq:triangle}.

\section{Reduction to a row and at most three columns}\label{sec:reduction}
We identify events with their indicators when adding or multiplying them. Probabilities of events are unconditional unless explicitly stated otherwise. Suppose
\begin{equation}\label{eq:range}
 0<\rho\le 2^{-18},\qquad |\mu-1/4|\le\rho,\qquad
 0<\delta\le2^{-28}\rho^2,\qquad \eps\le3\delta^2 .
\end{equation}
We use two facts from \cite[Theorem~1.1 and Lemma~2.2]{local}.
\begin{enumerate}
\item For $0<\delta\le1/128$ there is a rule of a single observation $hM$ or $Mx$, constant on an affine hyperplane of the observation space, at distance at most
$\sigma=20\delta+128\eps/\delta$ from $f$.
\item Let $D$ take values in $\{-1,0,1\}$, with $\theta=\E D^2\le\kappa^2/8$ and $0<\kappa\le1/4$. If all its conditional means given any nonzero row or column observation have modulus at most $1-\kappa$, then
\begin{equation}\label{eq:gap}
                       \|(I-P)D\|_2^2\ge\kappa^2\theta/16 .
\end{equation}
\end{enumerate}

\subsection{Selecting the levels}
Under \eqref{eq:range}, $\sigma\le404\delta$. Transpose if necessary so that the first fact gives a rule of $Z=hM$. Its constant on the hyperplane $L_1$ is zero since $\mu+\sigma<1/2$. Let $C=\{\E[f\mid Z]\ge1/2\}$. By majority,
\[
 \dist(f,C)\le\sigma,\qquad |\Prb(C)-1/4|\le\rho+\sigma,\qquad
 c_1:=\Prb(C\cap L_1)\le2\sigma .
\]
The last bound uses $\Prb(f=1,L_1)\le\sigma$.

If every other affine hyperplane meets $C$ in mass greater than $\rho$, keep just $L_1$ and put $\kappa=\rho$. Otherwise choose a second hyperplane $L_2$ with $c_2\le\rho$, where $c_i=\Prb(C\cap L_i)$. It cannot be the complement of $L_1$. Translate $M$ and change bases to make $Z$ the first row and $L_i=\{s_i=1\}$ for $i=1,2$ as in Theorem~\ref{th:finite}. Include $L_3=\{s_3=1\}$ and put $\kappa=1/8$. The same normalization with just $s_1$ works in the first case. These operations preserve the energy and distance. In the three-level case,
\[
 \Prb(C\setminus R_0)\le c_1+c_2\le2\rho,\quad
 \Prb(R_0\setminus C)\le5\rho,\quad c_3\le c_1+c_2.
\]
Every other hyperplane contains or bisects $R_0$, so meets $C$ in mass at least $1/16$.

With $Y_i=Mx_i$, set
\[
 A_i=L_i\cap\{\E[f\mid Y_i]\ge1/2\},\quad
 a_i=\Prb(A_i),\quad S=\sum_i a_i,\quad g=C\vee\bigvee_i A_i .
\]
On $L_i$ the conditional probability of $C$ given $Y_i$ is $2c_i$. Thus $a_i(1/2-2c_i)\le\sigma$, so $a_i\le3\sigma$. For $D=f-g$ we obtain
\begin{equation}\label{eq:theta}
         \theta=\dist(f,g)\le\sigma+S\le4040\delta\le\kappa^2/8.
\end{equation}
We check the hypothesis of \eqref{eq:gap}. Given $Z$, on $C$ we have $g=1$ and the mean of $f$ is at least $1/2$. Off $C$ the mean of $f$ is at most $1/2$ and that of $g$ at most $2S$. Given $Y_i$ on $L_i$, the same argument works on $A_i$, and off $A_i$ the mean of $g$ is at most $2c_i+S$ by pairwise independence. Given any column on an unselected level $L'$, the mean of $g$ is between $2\Prb(C\cap L')$ and $2\Prb(C)+S$. An event on the opposite level of that column contributes zero. Given any row other than $Z$ the mean is between $\Prb(C)$ and $\Prb(C)+2S$, since a row fixes just one bit of each column. These last two intervals lie in $[\kappa,1-\kappa]$.

\subsection{The cost of overlaps}
Write $p_i=2a_i$. Given $Z$, each active event has probability $p_i$ and two active events are independent. Three cannot be active simultaneously. Put
\begin{align*}
 N_*&=\sum_{i<j} A_i A_j,\qquad
 N=C+\sum_i A_i-g=\sum_i CA_i+(1-C)N_*,\\
 B&=\sum_i a_i c_i,\qquad W=\sum_{i<j}a_i a_j+2B,\qquad
 H=\sum_{i<j}p_ip_j\Prb(C\cap L_i\cap L_j).
\end{align*}
Counting separately on and off $C$ gives
\begin{equation}\label{eq:moments}
       \E N=W-H,\qquad \E N^2=W+H,\qquad \E g=\Prb(C)+S-W+H .
\end{equation}

For any function $\phi$ of $Z$ and one or two of the columns, let $V$ be the span of their input directions. Then
\begin{equation}\label{eq:projection}
 P\phi=\E[\phi\mid Z]+\sum_{x\in V\setminus\{0\}}
              \big(\E[\phi\mid Mx]-\E[\phi\mid Zx]\big).
\end{equation}
Indeed, in adapted bases, a rank-one frequency supported on the first row and the specified columns either uses just that row or has input direction in $V$. In each column group we remove the characters already counted on the shared bit. The terms in this decomposition are orthogonal.

For $CA_i$ the sup norm of its projection is at most $2a_i+2c_i$. For either $A_iA_j$ or $(1-C)A_iA_j$ the bound is $5S$. The row contributes at most $2S$. Conditioning on any of the three columns leaves at least one of the two events independent of that column. Both conditional means in each difference thus lie in $[0,S]$. Consequently
\begin{equation}\label{eq:sup}
 \|PN_*\|_\infty\le15S,\qquad \|PN\|_\infty\le17S+2\sum_i c_i
                  \le\min(9\rho,\kappa^2/64).
\end{equation}
For three levels use $\sum c_i\le2\rho+4\sigma$ and $S\le9\sigma$. For a single level the middle bound is at most $55\sigma$.

Since $(I-P)g=-N+PN$ and $DN\le0$, the mixed term in the squared norm for $f=g+D$ is at least $-2\|PN\|_\infty\theta$. Using \eqref{eq:gap} and $\|PN\|_2^2\le\|PN\|_\infty\E N$ yields
\begin{equation}\label{eq:base}
 \eps\ge W+H-\|PN\|_2^2+\kappa^2\theta/32
       \ge (1-9\rho)W+\kappa^2\theta/32.
\end{equation}

\subsection{The closest rule}
We record the distance formula separately so it applies to the examples as well. Put
\[
 t=\max\{0,\max_i(a_i-c_i)\},\qquad r=S-t .
\]

\begin{lemma}\label{lem:distance}
For a union $g$ of the form above with one or three levels, assume that $|\Prb(C)-1/4|$, $S$ and every $c_i$ are at most $1/32$. The events $A_i$ may be arbitrary column events on their indicated levels. Then
\begin{equation}\label{eq:distance}
              \delta(g)=r-W+H,\qquad |\delta-\delta(g)|\le\theta
\end{equation}
where $\theta=\dist(f,g)$.
\end{lemma}
\begin{proof}
A rule using a row other than $Z$ sees conditional probability of $C$ at most $2\Prb(C)$ on every chosen fibre, whether it uses that row or a column. Its distance to $C$ is at least $\Prb(C)-(4\Prb(C)-1)_+$ by integrating the error. This exceeds $2S$, whereas $\dist(C,g)\le S$.

Now fix the row $Z$. On an unselected level $L'$ of a column, if $\Prb(C\cap L')\le1/8$, the mean of $g$ given the column is at most $1/4+S$. Predicting zero cannot improve on $C\subseteq g$. Otherwise a column choice costs at least $1/8$ against $C$ on that level alone and hence more than $S$ against $g$. On $L_i$, the optimal column and row decisions are $A_i$ and $C$, respectively, by the conditional bounds $2c_i+S$ and $2S$ off those events. Both choices are contained in $g$. The rule can replace $C$ on at most one selected level. The largest gain in mass is $t$, and \eqref{eq:moments} gives the claim.
\end{proof}

\section{The finite lower bound}\label{sec:finite}
\subsection{A quadratic inequality with a remainder}
From \eqref{eq:base} and \eqref{eq:distance},
\[
  \theta\le 96\delta^2/\kappa^2\le2^{-21}\delta,\qquad
  \delta-\theta\le r\le S\le4040\delta .
\]
Pad the one-level case by two zero pairs $(a_i,c_i)$. Since $a_i\le t+c_i$,
\[
 S^2/3\le\sum_i a_i^2\le tS+B,\qquad
 W\ge Sr/2+3B/2.
\]
If $t\le r/2$, inserting $B\ge S^2/3-tS$ gives $W\ge r^2-t^2$. If $t\ge r/2$ use $W\ge Sr/2$. In particular
\begin{equation}\label{eq:gapW}
 \Delta=W-\tfrac34r^2\ge0,\qquad |t-r/2|\le 2\Delta/r,\qquad B\le 4\Delta/3 .
\end{equation}
For the last estimate use $3B/2\le\Delta+(r/2)(r/2-t)$.

For the rest of this section suppose $\eps\le3\delta^2/4$. This suffices for Theorem~\ref{th:finite}, since $E(u_\delta)\le3\delta^2/4$ by substitution. Take $\rho=2^{-18}$ there. We have $W\le0.751\delta^2$ by \eqref{eq:base}, hence $\Delta\le0.002r^2$. Thus $t>0.49r$ and $\sum_i(a_i-t)_+\le B/t\le3\Delta/r$. Since $\sum_i(t-a_i)=2t-r$, the other positive parts sum to at most $7\Delta/r$. It follows that
\begin{equation}\label{eq:close}
 r/3\le a_i\le r,\qquad \sum_i c_i\le4\Delta/r,\qquad
 \sum_i|a_i-r/2|\le16\Delta/r .
\end{equation}
In particular all three levels occur.

\subsection{The projection of a double intersection}
Let $B_i$ be the set defining $A_i$ on $s_i=1$ as in \eqref{eq:ext}, of density $p_i$. Convolution on $\F_2^{m-1}$ uses normalized counting measure. We convolve indicators, denoting them by their sets. Let $\{i,j,k\}=\{1,2,3\}$ in sums indexed by $i$. Formula \eqref{eq:projection} gives
\begin{equation}\label{eq:conv}
\begin{split}
 \|PN_*\|_2^2={}&\tfrac14\sum_{j<k}p_j^2p_k^2\\
 &+\tfrac18\sum_i\left[p_i(1-p_i)(p_j+p_k)^2+
                 \|B_j*B_k\|_2^2-p_j^2p_k^2\right].
\end{split}
\end{equation}
Indeed, given $Z$ the mean on the cell with $j,k$ active is $p_jp_k$. Given $Y_i$ it is $B_i(Y'_i)(p_j+p_k)/2$ on $s_i=1$, and $(B_j*B_k)(Y'_i)/2$ on $s_i=0$, since $Y'_i=Y'_j+Y'_k$. The conditional variances over the two bit levels give the second line.

The convolution is bounded above by $\min(p_j,p_k)$ and has mean $p_jp_k$. Set
\[
    g_{jk}=p_jp_k\min(p_j,p_k)-\|B_j*B_k\|_2^2\ge0 .
\]
Adding $\tfrac18\sum_{j<k}g_{jk}$ to \eqref{eq:conv} gives a function of the densities alone. At $p_i=r$ it is $15r^3/8-9r^4/8$. Its variation from this value is at most $100r^2\sum_i|p_i-r|\le3200r\Delta$. Indeed, expand the products, retaining the minimum as one factor. The absolute coefficients sum to at most $9/2$. Each product of three or four factors varies by at most $12r^2\sum_i|p_i-r|$ by telescoping, since $p_i\le2r$ and $r<1/4$.

Also $0\le N-N_*\le\sum_i CA_i$. Self-adjointness, \eqref{eq:sup} and \eqref{eq:close} give
\[
 \big|\,\|PN\|_2^2-\|PN_*\|_2^2\,\big|
     \le(32S+2\sum c_i)2B\le200r\Delta .
\]
The disjoint cells give $2H\le2r\sum_i p_ic_i=4rB$. Thus
\[
 \delta\le d_0(r)-(1-8r/3)\Delta+\theta,\qquad
 \eps\ge E(r)+(1-4096r)\Delta+\kappa^2\theta/32+\tfrac18\sum_{j<k}g_{jk}.
\]
If $\delta>d_0(r)$, then $u_\delta\le2r$ since $\delta\le r/(1-2^{-21})$ and $d_0(2r)=2r-3r^2$. For $0\le v\le2r$,
$0\le E'(v)/d_0'(v)\le(3v/2)/(1-3v/2)\le5r$. We conclude in both cases that
\begin{equation}\label{eq:deficit}
 \D\ge(1-4096r)\Delta+(\kappa^2/32-5r)\theta+\tfrac18\sum_{j<k}g_{jk}.
\end{equation}
The first two coefficients are positive by \eqref{eq:range} and $r\le4040\delta$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:finite}]
Equality forces $\theta=\Delta=0$, hence $p_i=r=u_\delta$, $c_i=0$, and each convolution takes only the values $0,r$. Every translate of $B_k$ meeting $B_j$ coincides with $B_j$. Thus the sets are translates of one another and the same intersection property holds for the translates of $B_j$ itself. For any $b\in B_j$, its stabilizer under translation equals $B_j+b$. This proves the claimed coset description.

Conversely, for \eqref{eq:ext} with the stated small parameter and mean, Lemma~\ref{lem:distance} gives distance $d_0(u_\delta)$, and $N=N_*$. All $g_{jk}$ vanish. Formula \eqref{eq:conv} and $\eps=\E N^2-\|PN\|_2^2$ give $E(u_\delta)$. The example at mean $1/4$ uses the indicated row mass, an integer multiple of $2^{-2k-2}$.
\end{proof}

\section{The limiting curve and the optimal configurations}\label{sec:curve}
Consider a subsequence on which $\eps\le3\delta^2$, which suffices for the lower bound. Take $\rho=\max(\delta^{1/4},|\mu-1/4|)$. Eventually \eqref{eq:range} holds. We have $\theta=O(\delta^2/\rho^2)=o(\delta)$ and $W=O(\delta^2)$, so $r\sim\delta$. With one level, $r=\min(a_1,c_1)$ and $W=2a_1c_1\ge2r^2$.

With three levels let $\ell_i$ be the mass of $C$ in the cell with $s_i=0$, $s_j=s_k=1$. Then $c_i=\ell_j+\ell_k$. Put
\[
  \alpha_i=a_i/r,\qquad l_i=\ell_i/r,\qquad x_i'=\alpha_i+l_i,\qquad T=\sum_i x_i'.
\]
For the minimization only, abbreviate $x_i'$ to $x_i$. From $a_i-c_i\le S-r$ and \eqref{eq:moments} we have
\begin{equation}\label{eq:constraints}
 0\le\alpha_i\le x_i,\quad \sum_i\alpha_i\ge1,\quad
 x_i\le T-1,\quad T\ge3/2,\quad \mu-1/4\le rT+\theta .
\end{equation}
The normalization of $r$ also gives $(\sum_i\alpha_i-1)(T-1-\max_i x_i)=0$. We may drop this identity for a lower bound. The cost is
\begin{equation}\label{eq:objective}
        W/r^2=2\sum_i\alpha_i(T-x_i)-3\sum_{i<j}\alpha_i\alpha_j .
\end{equation}

\begin{lemma}\label{lem:min}
For fixed $T\ge3/2$, the minimum of \eqref{eq:objective} under the first four constraints of \eqref{eq:constraints} is $\Psi(T)$. All minimizers up to permutation are in Table~\ref{tab:profiles}. Both rows apply at a shared endpoint. Here $z=(7-2T)_+/6$.
\end{lemma}
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & $(\alpha_1,\alpha_2,\alpha_3)$ & $(l_1,l_2,l_3)$\\
\midrule
$3/2\le T\le2$ & $(T-1,T-1,2-T)$ & $(0,0,0)$\\
$2\le T\le\gamma_*$ & $(T-1,1,0)$ & $(0,0,0)$\\
$\gamma_*\le T\le7/2$ & $(1-z,z,0)$ & $(T-2+z,1-z,0)$\\
$T\ge7/2$ & $(1,0,0)$ & $(T-2,b,1-b)$, $0\le b\le1$\\
\bottomrule
\end{tabular}
\caption{Minimizers at fixed total mass. At $\gamma_*$ the two profiles are distinct.}\label{tab:profiles}
\end{table}
\begin{proof}
For fixed $x$, the cost is affine in each $\alpha_i$ separately. While $\sum\alpha_i>1$, move a free variable to an endpoint without increasing the cost, stopping if the sum reaches one.

At a vertex of the box, one positive $\alpha_i=x_i$ gives cost at least $2$, since $x_i\ge1$ and $T-x_i\ge1$. With two, say $1,2$, the cost is $\sum_{i<j}x_ix_j+(x_1+x_2)x_3$. With all three it is $\sum_{i<j}x_ix_j$. To minimize this last sum, maximize the sum of squares subject to $x_i\le T-1$. Transferring mass from smaller to larger coordinates until one hits a bound gives, uniquely up to permutation, $(T-1,T-1,2-T)$ for $T\le2$ and $(T-1,1,0)$ for $T\ge2$. The costs are $1-(2-T)^2$ and $T-1$, respectively, both attained with $\alpha=x$.

On the face $\sum\alpha_i=1$ we have $c_i/r\ge\alpha_i$, so the cost is at least $(1+3\sum\alpha_i^2)/2\ge1$. This suffices for $T<2$. For $T\ge2$, order $\alpha_1\ge\alpha_2\ge\alpha_3$. At fixed $\alpha$ the variable cost is $2\sum_i(1-\alpha_i)l_i$. Fill the cheapest positions first up to $l_i=T-1-\alpha_i$. The choice
\[
              l=(T-1-\alpha_1,\alpha_1,0)
\]
is feasible since $\alpha_1+\alpha_2\le1\le T-1$. Writing $v=1-\alpha_1$, the resulting cost is
\[
       2+(2T-7)v+3v^2+(2\alpha_1+\alpha_2)\alpha_3 .
\]
The optimum is attained at $v=z\le1/2$ with $\alpha=(1-z,z,0)$. For $2\le T\le7/2$ the difference between this optimum and $T-1$ is $1/4-(T-2)^2/3$. Thus the face first ties at $\gamma_*$. Wherever it minimizes with $z>0$, the ordering is strict and fixes $l$. At $z=0$ the two last positions tie, giving precisely the last row of the table.

Finally, a minimum with $\sum\alpha_i>1$ cannot have two interior coordinates, since varying them by the same amount gives strictly negative second derivative. With just one interior coordinate the cost must be constant up to the upper endpoint, giving an optimal vertex. Such a vertex must have $\alpha=x$. Indeed a single positive coordinate can give $2$ only at $T=2$, where the minimum is $1$. For two positive coordinates the extra term must vanish. At $\alpha=x$ the partial derivative is $-(T-x_i)<0$, contradicting constancy. This exhausts the minima.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:curve}]
In the three-level case $\liminf T\ge\gamma$ by \eqref{eq:constraints}. Monotonicity and continuity of $\Psi$, together with \eqref{eq:base}, prove the lower bound. A subsequence with just one level already has lower limit at least $2$.

For sharpness let $\tau\downarrow0$. Use the three directions of \eqref{eq:ext} with column probabilities $a_i=\tau\alpha_i$ and exterior row masses $\ell_i=\tau l_i$. For finite $\gamma$ use Table~\ref{tab:profiles} with $T=\max(\gamma,3/2)$. Inside $R_0$ retain the entire cell except for mass $(3/2-\gamma)_+\tau$ removed from it. For $\gamma=-\infty$ use $T=3/2$ and remove $\sqrt{\tau}$ instead. For $\gamma=+\infty$ use $T=\tau^{-1/2}$ and keep $R_0$.

Make all masses dyadic to error $o(\tau^3)$, keeping zeros, by taking $m,n$ large enough. Choose arbitrary sets of the specified sizes, with density $2a_i$ on the free column entries. For $f=g$ the normalization gives $r=\tau+o(\tau^2)$. By substitution $W=\tau^2\Psi(\gamma)+o(\tau^2)$, $H=o(\tau^2)$ and $\|PN\|_\infty=o(1)$ by the first bounds of \eqref{eq:sup}. Lemma~\ref{lem:distance} gives $\delta=\tau+O(\tau^2)$, and $\eps=W+o(\tau^2)$ by \eqref{eq:moments}. The same identities give the prescribed scaled mean. At exact mean $1/4$ use Theorem~\ref{th:finite}.
\end{proof}

\begin{prop}\label{prop:profiles}
If $\eps/\delta^2\to\Psi(\gamma)$ under Theorem~\ref{th:curve}, with $\rho$ as above, the following conclusions hold.
\begin{enumerate}
\item For $\gamma<7/2$ the reduction eventually uses three levels, $\theta=o(\delta^2)$ and the normalized profiles approach the set in Table~\ref{tab:profiles} at $T=\max(\gamma,3/2)$, up to permutation.
\item For $\gamma\ge7/2$ we may relabel so that $a_1\sim c_1\sim\delta$, $\sum_{i>1}a_i=o(\delta)$ and $\dist(f,C\vee A_1)=o(\delta)$.
\end{enumerate}
\end{prop}
\begin{proof}
Below $7/2$ the one-level case is excluded. Strict growth on $[3/2,7/2]$ forces $T\to\max(\gamma,3/2)$. Equation \eqref{eq:base} with $\kappa=1/8$ gives $\theta=o(\delta^2)$. Every accumulation point minimizes the cost, so compactness and Lemma~\ref{lem:min} suffice.

On the upper plateau $W/r^2\to2$. With one level use $r=\min(a_1,c_1)$. With three, on subsequences of bounded $T$ apply the last row of the table to each limit point. If $T\to\infty$, the bound $Sr/2\le W$ keeps $\sum\alpha_i$ bounded. After relabeling, $l_1\to\infty$ and $2B\le W$ forces $\alpha_2,\alpha_3\to0$. Now $\alpha_1\ge1-o(1)$ and $c_1/r\ge1-\alpha_2-\alpha_3$. Their product is at most $W/(2r^2)$, proving the claim since $\theta=o(\delta)$.
\end{proof}

\section{The boundary of the upper plateau}\label{sec:upper}
We prove Theorem~\ref{th:upper}. Take any sequence with $\delta\downarrow0$, $\mu\to1/4$, $x=\mu-1/4\ge x_0(\delta)$ and $\eps\le2\delta^2$. By taking subsequences we may assume that $x/\delta$ has an extended limit, necessarily at least $7/2$. By Theorem~\ref{th:curve} and Proposition~\ref{prop:profiles}, with the same choice of $\rho$,
\[
 a=a_1\sim\delta,\qquad c=c_1\sim\delta,\qquad e=\sum_{i>1}a_i=o(\delta),
 \qquad\theta=o(\delta),\qquad \kappa^2/\delta\to\infty .
\]
Our aim is to show that eventually $e=\theta=|a-c|=0$. Applied to any sequence violating this assertion, the argument below gives a contradiction and so gives a uniform neighborhood.

\subsection{Comparison with one column}
Put $g_1=C\vee A_1$, $N_1=CA_1$, $s=\min(a,c)$, $b=\max(a,c)$ and $h=b-s$ in this section. By Lemma~\ref{lem:distance} and \eqref{eq:projection},
\begin{align}
 u&=\delta(g_1)=s(1-2b),\qquad
 PN_1=\ind_{L_1}(2a C+2c A_1-4ac),\label{eq:one}\\
 \eps(g_1)&=2ac(1-2a)(1-2c)=2u^2+2uh .\notag
\end{align}
For the energy formula, the residual vanishes off $L_1$. On $L_1$ it equals $-(C-2c)(A_1-2a)$, a product of conditionally independent centered factors up to sign. Write $F=N-N_1$. Then $0\le F\le\sum_{i>1}A_i$ and $\E F=W-H-2ac$. From \eqref{eq:base} and \eqref{eq:sup},
\begin{equation}\label{eq:rough}
 \eps\ge 2u^2+2uh+(1-o(1))(W-2ac)+\kappa^2\theta/32 .
\end{equation}
Indeed, the projection cost difference is $\langle PN+PN_1,F\rangle=o(1)\E F$. Since $\delta\le u+e+\theta$ and $u\sim\delta$, the one-level case follows at once.

For three levels set
\[
 w=a+2\ell_1,\qquad J=2(a_2\ell_3+a_3\ell_2)+a_2a_3 .
\]
Then $W=2ac+we+J$, $J=O(\delta e)$ and $0\le H\le J$. The last bound follows from the three terms $4aa_2\ell_3,4aa_3\ell_2,4a_2a_3\ell_1$. Since $\Prb(C)\le1/4+c+\ell_1$, the mean also gives the direct bound
\[
        x\le c+\ell_1+a+e+\theta,\qquad
        \ell_1\ge(3/2-o(1))\delta .
\]
Consequently $a_i<c_i$ for $i=2,3$ and $t=(a-c)_+$. In particular
\begin{equation}\label{eq:tail}
 \delta(g)=u+(1-w)e-J+H,\qquad x\le\ell_1+b+\delta+2\theta .
\end{equation}
For the latter use $\E g=\Prb(C)+t+\delta(g)$. If $w/\delta\to\infty$, \eqref{eq:rough} and $2\delta^2\le2u^2+(4+o(1))\delta(e+\theta)$ force $e=\theta=h=0$. It remains to handle subsequences with $w=O(\delta)$.

\subsection{The first variation in the extra columns}
We claim that
\begin{align}
 2\langle PN_1,F\rangle&\le4aJ+4ac(1-2a)e,\label{eq:mix}\\
 \|PF\|_2^2&\le w^2e+O(\delta J+\delta e^2).\label{eq:small}
\end{align}
For \eqref{eq:mix} note $\E[\ind_{L_1}CF]\le2a_2\ell_3+2a_3\ell_2\le J$ and $\E[A_1 F]\le ae$. In \eqref{eq:one} combine the negative term on $A_1$ with $2cA_1$ and discard it elsewhere.

For \eqref{eq:small} it suffices by orthogonality in \eqref{eq:projection} to sum the squared norms of the four conditional means given $Z,Y_1,Y_2,Y_3$. The first two means are at most $2e$, so contribute $O(\delta e^2)$ since $\E F=O(\delta e)$. Given $Y_2$ off $A_2$ the mean is at most $a_3$. On $A_2$ use $F\le C+A_1+A_3$ to bound the mean by $2c_2+a+a_3=w+2\ell_3+a_3$. As $\ell_3\le c=O(\delta)$, the contribution is at most $a_2 w^2+O(\delta J+\delta e^2)$. Interchanging $2,3$ proves the claim.

Use \eqref{eq:mix}--\eqref{eq:small} in the first inequality of \eqref{eq:base} and $\delta\le u+(1-w)e+\theta$ in $2\delta^2$. This gives
\begin{align}
 \eps-2\delta^2\ \ge{}&2uh+(\kappa^2/32-O(\delta))\theta+(1-O(\delta))J
       -(2+O(\delta))e^2 \notag\\
 &+ e\big[(w-4u)(1-w)-4ac(1-2a)\big].\label{eq:critical}
\end{align}
To estimate the bracket, abbreviate $p_0=p_*(\delta)$ and $w_0=w_*(\delta)$, where the functions are those of Theorem~\ref{th:upper}. By \eqref{eq:tail},
\[
 \delta-u=e+O(\delta e+\theta),\qquad
 s=p_0-e+O(\delta e+\delta h+\theta),
\]
since $s(1-2s)=u+2sh$. The second inequality of \eqref{eq:tail} and $x\ge x_0(\delta)$ imply
\[
 w\ge w_0+p_0+a-2b-4\theta\ge w_0+e-O(\delta e+h+\theta).
\]
Use the identity
\begin{align*}
 &(w-4u)(1-w)-(w_0-4\delta)(1-w_0)\\
 &\qquad=(1-w-w_0+4u)(w-w_0)+4(1-w_0)(\delta-u).
\end{align*}
Here $1-w-w_0+4u=1+O(\delta)$ and $ac(1-2a)=\delta p_0+O(\delta(e+h+\theta))$. Using $(w_0-4\delta)(1-w_0)=4\delta p_0$, the bracket in \eqref{eq:critical} is at least
\[
                         (5-O(\delta))e-O(h+\theta).
\]
The mixed errors $O(eh+e\theta)$ are absorbed by $2uh$ and the $\theta$ term, since $e=o(\delta)$ and $\delta=o(\kappa^2)$. The remaining coefficient of $e^2$ is at least $3-o(1)$. This proves the claimed vanishing. Necessity and sufficiency of the equality conditions follow from \eqref{eq:one} and Lemma~\ref{lem:distance}.

\subsection{Sharpness of the boundary}
Fix a sufficiently small $d>0$. Choose dyadic $q\uparrow p_*(d)$ strictly from below and set $u=q(1-2q)$. Take dyadic $e,w$ with $0<e<(d-u)/2$ and $0\le w_*(u)-w\le e^2$. Set
\[
  (a_1,a_2,a_3)=(q,e,0),\qquad
  (\ell_1,\ell_2,\ell_3)=((w-q)/2,q,0)
\]
and include all of $R_0$ in $C$. All masses are realizable in sufficiently large dimensions. For $f=g$ we have $a=c=q$, $J=H=\theta=0$ and
\[
 \delta=u+(1-w)e,\qquad x=\delta+(q+w)/2 .
\]
Here $F=(C\vee A_1)A_2$. On $L_1$, $F=A_1A_2$ because $\ell_3=0$. Thus \eqref{eq:mix} is exact. Also $\E[F\mid Y_2]=w A_2$, giving $\|PF\|_2^2\ge w^2e$. Subtracting $2\delta^2$ now gives the reverse estimate
\[
 \eps-2\delta^2\le e[(w-4u)(1-w)-4uq]-2(1-w)^2e^2<0.
\]
Here the bracket is nonpositive by monotonicity in $w$. Since $u<\delta<d$ and the two root functions are increasing, $x_0(\delta)-x$ is positive and tends to zero. This completes the proof of Theorem~\ref{th:upper}.

\section{Near equality and the dyadic parameter}\label{sec:near}
Throughout this section suppose $\mu\to1/4$, $\delta\to0$ and $0<\D=o(\delta^3)$. Fix $\rho=2^{-18}$. Since $E(u_\delta)=3\delta^2/4-3\delta^3/4+O(\delta^4)$ we eventually have $\eps\le3\delta^2/4$. Thus \eqref{eq:close} and \eqref{eq:deficit} apply, with $\kappa=1/8$. In particular
\begin{equation}\label{eq:smallD}
 \Delta+\theta+\sum_{j<k}g_{jk}=O(\D),\quad
 \delta=d_0(r)+O(\D),\quad r\sim\delta,\quad
 p_i=u_\delta+O(\D/r),\quad \sum_i c_i=O(\D/r).
\end{equation}
For the second assertion use $\delta(g)=d_0(r)-\Delta+H$ and $H\le2rB$. Recall that $L=\D/\delta^2=o(\delta)$.

\subsection{Rounding the column sets}
Write $|A|$ for normalized counting measure in the free column space, and $\eta=\D/r^3=o(1)$.
\begin{lemma}\label{lem:round}
There are cosets $K_i$ of a common subspace $K$ with $|B_i\triangle K_i|=O(\eta r)$ for each $i$. Their density $u=|K|$ is the unique nearest power of two to $u_\delta$ for all sufficiently large indices.
\end{lemma}
\begin{proof}
For two of the sets, denoted $U,V$, let $w=U*V$ and $A=\{w\ge0.95r\}$. By \eqref{eq:smallD}, $|U|,|V|=r+O(\eta r^2)$ and
\[
 \int w=|U||V|,\qquad
 \int w\big(\min(|U|,|V|)-w\big)=O(\eta r^3).
\]
Outside $A$ the integral of $w$ is $O(\eta r^2)$. On $A$ the same bounds and $||U|-|V||=O(\eta r^2)$ give
\[
 (1-O(\eta))r\le |A|\le1.1r,\qquad
 \int_A |U\triangle(V+s)|\,ds=O(\eta r^2).
\]
For $s,t\in A$, $|V\cap(V+s+t)|\ge1.90r-|U|\ge0.88r$. Integration over translations gives $|K|\le1.2r$ for $K=A+A$. If $h=s+t\in K$, both $A+s$ and $A+t$ lie in $K$, so $|A\cap(A+h)|\ge2|A|-|K|>|A|/2$. For any $h,h'\in K$ the corresponding two intersections meet. Thus $h+h'\in K$, and $K$ is a subspace.

By the triangle inequality,
$\int_{A\times A}|V\triangle(V+s+t)|\,ds\,dt=O(\eta r^3)$.
Each $h\in K$ has convolution weight at least $2|A|-|K|$. Dividing by $(2|A|-|K|)|K|$ bounds the mean cost of translation over $K$ by $O(\eta r)$. Rounding $V$ by majority on each coset costs at most this much, since $\min(v,1-v)\le2v(1-v)$ for a relative density $v$. As $|K|\ge|A|$ and $|V|\sim r$, exactly one coset remains. A good translation in $A$ gives the same conclusion for $U$.

Apply this argument to pairs $1,2$ and $1,3$. Distinct affine subspaces of densities asymptotic to $r$ differ on mass at least $(1-o(1))r$, so the two approximations to $B_1$ coincide. The common density $u$ differs from $u_\delta$ by $O(L)=o(\delta)$. The separation of consecutive powers of two proves uniqueness.
\end{proof}

\subsection{The cost of holes and additions}
For the convolution norms alone translate each $B_i$ so that $K_i$ becomes $K$. These translations preserve the norms. Put
\[
 b_i=|K\setminus B_i|,\quad v_i=|B_i\setminus K|,\quad
 e_i=b_i+v_i,\quad e=\sum_i e_i=O(L),\quad \phi_i=p_i-u=v_i-b_i.
\]
Let $D_i=\ind_{B_i}-\ind_K$. Expanding
\[
       B_j*B_k=u\ind_K+\ind_K*(D_j+D_k)+D_j*D_k
\]
gives
\[
 \|B_j*B_k\|_2^2=u^3-2u^2(b_j+b_k)+O(ue^2).
\]
Indeed $\ind_K*D_i=-b_i$ on $K$, while
$\|\ind_K*D_i\|_2\le\sqrt u\,e_i$,
$\|D_j*D_k\|_2\le e_j\sqrt{e_k}$ and
$|\langle u\ind_K,D_j*D_k\rangle|\le u e_j e_k$ by convolution inequalities. The comparison term is
\[
 p_jp_k\min(p_j,p_k)=u^3+u^2(\phi_j+\phi_k+\min(\phi_j,\phi_k))+O(ue^2).
\]
Since $\sum_{j<k}\min(\phi_j,\phi_k)=\sum_i\phi_i-\tfrac12\sum_{j<k}|p_j-p_k|$,
\begin{equation}\label{eq:loss}
 \begin{split}
  8\D\ge\sum_{j<k}g_{jk}
    &=u^2\sum_i(b_i+3v_i)+O(r\D+ue^2)\\
    &=u^2[2e+3(u_\delta-u)]+o(\D).
 \end{split}
\end{equation}
Here $ue^2=O(\eta\D)$ and \eqref{eq:smallD} controls the differences between the three densities. Adding a point outside the subspace costs three times as much to first order as removing one inside it.

\subsection{The metric and the triangle}
Restore the original translates of all three sets. To compare with actual equality cases first replace $f$ by $g^0$, the union of the original three column events and $C_0=C\cap R_0$. This costs at most $\theta+\sum c_i=O(\D/r)=o(L)$. Replacing the three column sets by $K_i$ costs at most $e/2$. The resulting function has distance $d_0(u)>0$ from $\C$ by Lemma~\ref{lem:distance}, has mean tending to $1/4$, and belongs to $\Ext$ eventually.

We spell out why no different choice of directions can improve this rounding. Any competitor in $\Ext$ within $o(\delta)$ of $f$ has the same density parameter $u$ by the 1-Lipschitz property of distance to $\C$ and dyadic separation. Both functions approach their respective affine cells in measure, since their means tend to $1/4$ and their exterior masses tend to zero. Distinct affine cells of codimension two have symmetric difference at least $1/4$. Thus the cells agree. The annihilator of the direction space of $R_0$ consists of zero and the three rank-one matrices $h^\top x_i^\top$. Their common left factor determines the row and their right factors the three columns. They cannot have a common right factor. This also fixes the orientation when transposition is allowed. In these coordinates the competing free sets are still cosets of a common subspace. A change of output basis preserving the first row acts by a common invertible map on the remaining entries, up to translations on the active levels.

If a competing column set has distance $l_i'$ from $B_i$, the distance between the two unions conditional on the cell with $i,j$ active is between $(1-O(u))(l_i'+l_j')$ and $l_i'+l_j'$. For the lower bound count the disjoint events where one decision differs and the other is zero for both rules. Use independence of the two free columns. The three cells each have mass $1/4$. Thus every competing coset must be within $o(u)$ of the corresponding $B_i$. It equals $K_i$, since distinct cosets of density $u$, even of different subspaces, differ on mass at least $u$. It follows that
\begin{equation}\label{eq:metric}
             \dist(f,\Ext)=e/2+o(L).
\end{equation}
The same formula holds for the class with distance constrained to $\delta$ if $\delta=d_0(u)$.

For the mean constraint, the mass outside $R_0$ of $g^0$ is
$\tfrac14\sum_{j<k}(p_j+p_k-p_jp_k)=U(u_\delta)+O(\D/r)$.
If the required mass $\mu-U(u)$ is available, choose a row set nested with $C_0$. The necessary and sufficient extra cost inside $R_0$ is
\[
  |\Prb(C_0)-(\mu-U(u))|
       =\tfrac32|u_\delta-u|+o(L).
\]
Otherwise there can be no competitor at distance $o(\delta)$ with that mean.

As $e\ge\sum_i|\phi_i|\ge3|u_\delta-u|-O(\D/r)$, \eqref{eq:loss} and \eqref{eq:metric} give the two bounds in \eqref{eq:triangle} up to $o(1)$. In particular $-8/3-o(1)\le\lambda\le8/9+o(1)$.

\begin{center}
\begin{tikzpicture}[x=2.1cm,y=.79cm,font=\footnotesize]
\fill[curve!10] (-2.666667,4)--(0,0)--(.888889,1.33333)--cycle;
\draw[->] (-3.15,0)--(1.48,0) node[right] {$\lambda$};
\draw[->] (0,-.16)--(0,4.65) node[above] {$R$};
\draw[thick,curve] (-2.666667,4)--(0,0)--(.888889,1.33333)--cycle;
\draw[densely dashed,black!45] (-2.666667,0)--(-2.666667,4)--(0,4) (.888889,0)--(.888889,1.33333);
\foreach \x/\y in {-2.666667/4,0/0,0/2,.888889/1.33333}{\fill[nodecolor] (\x,\y) circle [radius=1.8pt];}
\node[below] at (-2.666667,0){$-8/3$};
\node[below] at (.888889,0){$8/9$};
\node[below left] at (0,0){$0$};
\node[right] at (0,4){$4$};
\node[above right] at (0,2){$2$};
\node[above,rotate=-15.75] at (-1.6,3.2){$R=2-3\lambda/4$};
\end{tikzpicture}\\
\begin{minipage}{.93\linewidth}\small
\textbf{Figure 2.} The limiting region in Theorem~\ref{th:triangle}. The highest point has $\lambda=-8/3$. Prescribing the distance selects the vertical section at zero whenever $\delta=d_0(u)$.
\end{minipage}
\end{center}

\subsection{Realizing every point}
Fix a pair $(\lambda_0,R')$ in the triangle and put
\[
 A=R'/3-\lambda_0/2,\qquad B'=R'/3+\lambda_0/2,\qquad
 C'=\tfrac12(1-R'/2-3\lambda_0/8).
\]
All three numbers are nonnegative. Let $u=2^{-k}\to0$ and let $q\to0$ through positive powers of $1/2$. In each free column start with the same subspace of density $u$, remove mass $Auq$ and add mass $B'uq$ outside it. Use identical sets in the three columns, of common density $p$. Give the exterior row cells masses $\ell_1=C'u^2q$, $\ell_2=\ell_3=0$. Round the modifications to dyadic numbers to relative error $o(1)$, keeping zeros and equalities. Take the row mass inside $R_0$ to be
\[
                 1/4-U(p)-(1-p)^2\ell_1 .
\]
This dyadic mass is available by choosing the row length last. Take $f$ to be the union, with mean exactly $1/4$.

Here $r=p$, $W=3p^2/4+2p\ell_1$, $H=p^2\ell_1$ and
$\delta=d_0(p)-(2p-p^2)\ell_1$ by Lemma~\ref{lem:distance}. The change of the squared projection norm from $N_*$ to the full excess count is $O(u^2\ell_1)$ by \eqref{eq:sup} and $\E(N-N_*)\le 2p\ell_1$. Also $E(u_\delta)-E(p)=O(u^2\ell_1)$. Formula \eqref{eq:conv} and the expansion preceding \eqref{eq:loss}, now with all $p_i=p$, give
\[
 \D=\big[\tfrac38(A+3B')+2C'+o(1)\big]u^3q\sim u^3q .
\]
Thus $L\sim uq$ and $(u_\delta-u)/L\to B'-A=\lambda_0$. The original subspace is the unique close coset in each direction, so \eqref{eq:metric} gives $R\to3(A+B')/2=R'$. This proves Theorem~\ref{th:triangle}. Maximizing $R$ and $R+3|\lambda|/2$ gives $4$ and $8$, both attained at the left vertex. At $(0,2)$ we can take equal modifications and $C'=0$, giving $\delta=d_0(u)$ exactly. This proves Corollary~\ref{cor:constants}.

\section{The arithmetic restriction at mean one quarter}\label{sec:grid}
Here $n$ is always measured after the normalization of Section~\ref{sec:reduction}. We first illustrate why the scale in Theorem~\ref{th:triangle} matters. Use a subspace $K$ of density $u=2^{-k}$ in each column and delete a subspace $K'$ of density $uq$ in it, where $q=2^{-l}$ with $l\ge2$. Take $C\subseteq R_0$ of mass $1/4-U(p)$ for $p=u(1-q)$. The convolution of $K\setminus K'$ with itself equals $p$ on $K'$, $u(1-2q)$ on $K\setminus K'$ and zero elsewhere. Hence
\[
           \delta=d_0(p),\qquad \D=\tfrac38 u^3 q(1-q)(1-2q).
\]
With $q=1/4$ this gives $\D=O(\delta^3)$ but distance at least $\delta/4$ from equality for large $k$, by dyadic separation and the Lipschitz property of $\delta$. When $q\to0$, completing the columns costs exactly $U(u)-U(p)$ and is optimal by the exterior mass difference and the cell argument of Section~\ref{sec:near}. For $u=q^2$ the ratio of this cost to $L$ is $4+4q+O(q^2)$. Thus the asymptotic constant $4$ need not hold without the $o(1)$ term.

\begin{prop}\label{prop:grid}
In the setting of Theorem~\ref{th:triangle} with $\mu=1/4$, eventually $n\ge k+1$. The row mass for equality at density $u=2^{-k}$ is available precisely when $n\ge2k+2$. If $n<2k+2$, put $v=2^{-\lfloor(n-2)/2\rfloor}$. Then
\begin{equation}\label{eq:gridcost}
 \dist(f,\Ext_{\mathrm{mean}=1/4})=2\big(U(v)-U(u)\big)+O(L)\sim 3(v-u).
\end{equation}
Along any of the following ranges the sharp lower bound for $\liminf\D/u^4$ is
\[
\begin{array}{c|ccc}
 n & 2k,\ 2k+1 & 2k-1 & k+1\le n\le2k-2\\ \hline
 \text{lower bound} & 1/16 &5/16&9/16 .
\end{array}
\]
In particular $\D=o(\delta^4)$ forces compatibility of the grid.
\end{prop}
\begin{proof}
We have $\Prb(C_0)=1/4-U(u_\delta)+O(\D/r)=1/4-3u/2+o(u)$. For $n\le k$ the difference from $1/4$ divided by $u$ would be an integer. Also $1/4-U(u)$ has odd numerator at denominator $2^{2k+2}$ for large $k$. This proves the grid assertions.

In the incompatible case $v\ge2u$ and $v\to0$. Enlarge $K$ to a subspace of density $v$, keeping the coset translations, and adjust the row set by inclusion. The exterior mass increases by $U(v)-U(u)$ from the rounded function, and the row mass changes by the same amount up to $O(L)$. This gives the upper estimate. Any better competitor is at distance $o(1)$, hence has parameter tending to zero, the same cell and the same orientation. Its parameter must be at least $v$. The difference of exterior masses gives the lower estimate after doubling, since the means agree.

For the last assertion pass to a subsequence on which $\D=O(u^4)$, since an infinite lower limit requires no proof. Then $h=(u_\delta-u)/u^2=O(1)$. Write
\[
 \Prb(C_0)=1/4-3u/2+j2^{-n},\qquad j\in\mathbb Z .
\]
Expanding $U(u_\delta)$ and using \eqref{eq:loss} gives
\[
 h=\tfrac12-\tfrac23 j\,2^{2k-n}+o(1),\qquad
 \D/u^4\ge\tfrac38\big(3h_++(-h)_+\big)+o(1).
\]
Indeed $v_i-b_i=h u^2+O(u^3)$ in each column. The piecewise linear minimum is found by taking the two integers bracketing the zero of the expression for $h$. For $n=2k+1,2k,2k-1$ the minimizing $j$ is $2,1,1$, respectively. For $n\le2k-2$ it is zero.

To attain the bounds, choose $C=C_0$ of the displayed mass with the minimizing $j$. Solve $U(p)=1/4-\Prb(C_0)$ near $u$. In all three columns adjust the same subspace of density $u$ by additions only or deletions only to reach this $p$ within $u^8$, using $m\ge8k+1$. Before correcting the mean, the distance is $d_0(\widetilde p)$ for the rounded density $\widetilde p$ and the deficit is exactly one eighth of the sum of the three convolution deficits by \eqref{eq:conv}. Their expansion in Section~\ref{sec:near} attains the stated leading coefficients. Altering $O(u^8)$ of the values gives exact mean $1/4$ and changes the residual norm by $O(u^4)$, hence its square by $O(u^5)$. The distance changes by $O(u^8)$, so the leading coefficient is unchanged. The active row and plane are fixed by the cell, as before.
\end{proof}


\begin{thebibliography}{10}
\bibitem{chen} S. Chen,
Quantitative stability for Young's convolution inequality and the Hausdorff--Young inequality on locally compact groups,
\hx{2612.05004v1} (2026).
\bibitem{et} T. Eisner and T. Tao,
Large values of the Gowers--Host--Kra seminorms,
\ax{1012.3509} (2010).
\bibitem{fi} Y. Filmus and F. Ihringer,
Boolean degree 1 functions on some classical association schemes,
\emph{J. Combin. Theory Ser. A} \textbf{162} (2019), 241--270.
\doi{10.1016/j.jcta.2018.11.006}. See \ax{1801.06034v4} for the correction to Conjecture~6.1.
\bibitem{flm} Y. Filmus, A. Li and D. Minzer,
An FKN theorem for the binary Grassmann scheme, \ax{2608.11320} (2026).
\bibitem{fkn} E. Friedgut, G. Kalai and A. Naor,
Boolean functions whose Fourier transform is concentrated on the first two levels,
\emph{Adv. Appl. Math.} \textbf{29} (2002), 427--437.
\doi{10.1016/S0196-8858(02)00024-6}.
\bibitem{class} L. Pezzullo,
Classification and sharp stability of Boolean degree-one functions on binary matrices,
\hx{2612.13443v1} (2026).
\bibitem{local} L. Pezzullo,
Sharp local stability, extremizers and bias dependence for Boolean degree-one functions on binary matrices,
\hx{2701.00573v1} (2027).
\bibitem{rs} A. Rubinstein and M. Safra,
Boolean functions whose Fourier transform is concentrated on pairwise disjoint subsets of the input,
\ax{1512.09045} (2015).
\bibitem{shao} X. Shao,
Additive energies of subsets of discrete cubes,
\emph{Proc. Roy. Soc. Edinburgh Sect. A} \textbf{156} (2026), 944--965.
\doi{10.1017/prm.2024.126}.
\end{thebibliography}
\end{document}